\documentclass[journal]{IEEEtran}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,graphicx,enumitem,cite,xcolor}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{assumption}{Assumption}
\newtheorem{example}{Example}
\newtheorem{remark}{Remark}
\newcommand{\RR}{\mathbb R}\newcommand{\NN}{\mathbb N}\newcommand{\BB}{\mathbb B}
\newcommand{\cH}{\mathcal H}\newcommand{\cD}{\mathcal D}\newcommand{\cS}{\mathcal S}\newcommand{\cA}{\mathcal A}\newcommand{\cU}{\mathcal U}
\newcommand{\As}{\cA^{*}}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\dom}{dom}\DeclareMathOperator{\cl}{cl}
\newcommand{\eps}{\varepsilon}\newcommand{\toto}{\rightrightarrows}
\newcommand{\GST}[1]{\cite[#1]{GST}}
\setlist[enumerate]{leftmargin=*,itemsep=1pt,topsep=2pt}
\setlist[itemize]{leftmargin=*,itemsep=1pt,topsep=2pt}

\begin{document}
\title{Zubov's Equation for Hybrid Inclusions:\\ Domains of Attraction of Known and Unknown Attractors}
\author{Ivan O. Shevchenko\thanks{Ivan O. Shevchenko is with the Department of Applied Mathematics, University of Waterloo, Waterloo, ON, Canada (e-mail: \mbox{i3shevch@uwaterloo.ca}).}}
\maketitle

\begin{abstract}
Zubov's theorem describes the domain of attraction of an equilibrium of a differential equation by the solution of a first-order partial differential equation. We prove a corresponding result for hybrid
inclusions, that is, for systems with set-valued flow and jump maps, under the hybrid basic conditions only: solutions may be nonunique, may end, and need not depend continuously on their initial points, and flows and
jumps may compete. The target is any compact pre-asymptotically stable set. It may be an equilibrium, or an enclosure of an attractor that is not known: a compact set, found by strict inequalities, that has
the same domain of attraction as the attractor inside. We show that the transformed maximal cost $W$ over all solutions is the largest upper semicontinuous subsolution of the Zubov equation, and the infimum of the supersolutions that are
locally Lipschitz outside the target, although $W$ itself is discontinuous in general. The proof adds one scalar state to the system, applies a known converse Lyapunov theorem to the lifted system, and integrates the added state out. As a consequence, for every compact part of the domain of
attraction there is a neural network that satisfies the strict Zubov inequalities between two of its levels and certifies this part; to verify the certificate, one does not need to know the attractor. An example with an attractor that is not known and an uncertain reset is verified with the solver dReal.
\end{abstract}

\section{Introduction}\label{sec:intro}
\IEEEPARstart{Z}{ubov's} theorem \cite{Zubov} characterises the domain of attraction (DOA) of an equilibrium of $\dot x=f(x)$ as the set $\{W<1\}$, where $W$ solves $\inner{\nabla W(x)}{f(x)}=-\alpha(x)(1-W(x))$, $W=0$ at the equilibrium, and $\alpha$ is a positive cost.
In contrast to a Lyapunov function, $W$ is the solution of an equation with given data. It can therefore be computed or learned, and every function that satisfies the corresponding inequality gives a certified part of the DOA. This is the basis of recent methods with neural networks
\cite{KSX,LMFZ}. The theorem has been extended to perturbed differential equations \cite{CGW}, to state constraints \cite{GZ}, and to discrete-time systems with disturbances \cite{SFL}.

This paper treats hybrid inclusions
\begin{equation}\label{eq:H}
 \dot x\in F(x),\ x\in C;\qquad x^+\in G(x),\ x\in D,
\end{equation}
in the framework of Goebel, Sanfelice and Teel \cite{GST}. Three things change. First, the DOA is a worst-case notion, since from one point there can be many solutions, and flowing and jumping can both be possible. Second, the value function $W$ is in general discontinuous, even for smooth
single-valued data (Example~\ref{ex:disc}). Third, the attractor is often not an equilibrium but a cycle, or a larger set caused by sampling, switching or uncertainty, for which there is no formula. Zubov's equation starts from the attractor, where the cost vanishes; if it is not known, there is no equation to solve.

\emph{Contributions.}
\begin{enumerate}
 \item \emph{Zubov equation.} For a flow cost $\alpha$ and a jump cost $\beta$ that vanish exactly on a compact pre-asymptotically stable set $E$, let $V$ be the maximal cost of the solutions from a point and $W=1-e^{-V}$. Then the DOA of $E$ is $\{W<1\}$ (Theorem~\ref{thm:V}). $W$ is the largest subsolution, in the viscosity sense, of
 \begin{multline}\label{eq:zubov}
  \max\Bigl\{\max_{f\in F(x)}\inner{\nabla W(x)}f+\alpha(x)(1-W(x)),\\ \max_{g\in G(x)}\bigl[1-e^{-\beta(x)}(1-W(g))\bigr]-W(x)\Bigr\}=0,
 \end{multline}
 where the first expression is present for $x\in C$ and the second one for $x\in D$, and the infimum of the supersolutions that are locally Lipschitz outside $E$ (Theorem~\ref{thm:main}). About the system nothing is assumed besides the hybrid basic conditions: no continuity of $W$, no Lipschitz condition, no transversality, no completeness of solutions.
 \item \emph{Unknown attractors.} $E$ can be an equilibrium or another known attractor. It can also be an \emph{enclosure} of an attractor $\As$ that is not known. An enclosure is found by three strict inequalities (Section~\ref{sec:encl}), $\As$ and $E$ have the same DOA, and then the results are even simpler: the costs need no growth condition near $E$, and $W$ is the
 infimum of supersolutions that are smooth on all of $\RR^n$. The attractor does not appear in the equation.
 \item \emph{A short proof by lifting.} Smooth supersolutions are usually obtained from value functions of perturbed systems and a smoothing procedure. We obtain them from the converse Lyapunov theorem of Cai, Teel and Goebel \cite{CTG2}, used as a black box. The theorem is applied to the system with one additional state $y$ that carries the exponential of the cost; the Lyapunov function of the lifted system is
 cut off and integrated over $y$ (Lemma~\ref{lem:lift}).
 \item \emph{Consequences for learning and verification} (Section~\ref{sec:comp}). Every compact part of the DOA is certified by a neural network with one hidden layer that satisfies the strict form of \eqref{eq:zubov} between two levels. Costs of arbitrary simulated solutions, also for set-valued data, are lower bounds of $W$, and the best fit of such data by supersolutions is $W$. In Section~\ref{sec:example} we verify an example with dReal \cite{dReal}.
\end{enumerate}

\emph{Related work: Zubov's method.} For perturbed Lipschitz differential equations, Camilli, Gr\"une and Wirth \cite{CGW} proved that $W$ is the unique bounded continuous viscosity solution with $W(0)=0$, and that it lies between all semicontinuous sub- and supersolutions with the right sign at the origin. There are versions for compact target sets \cite{CGWsets}, for costs that can vanish outside the attractor, where uniqueness can fail \cite{Malisoff}, for state constraints \cite{GZ}, for control \cite{CGWcontrol}, and in discrete time \cite{XZL,SFL}.
In these results the data are Lipschitz, or continuous in discrete time, each input gives one solution, and $W$ is continuous. For hybrid inclusions none of this holds. Theorem~\ref{thm:main} keeps the characterisation by sub- and supersolutions, but the supersolutions have to be locally Lipschitz outside $E$, and $W$ is their infimum. For Lipschitz differential equations, smooth supersolutions that converge to $W$ were constructed in \cite{Xue,JonesPeet} by smoothing $W$; this needs its Lipschitz continuity.
Goreac and Serea showed for controlled diffusions \cite{GoreacSereaDiff} and for controlled Markov processes with random jumps \cite{GoreacSerea} that a discounted optimal cost is the largest upper semicontinuous subsolution of its equation and that its sublevel set $\{V<1\}$ is the domain of stabilisability. There the data are Lipschitz, the jumps occur at random times with a bounded rate, not on a jump set, and supersolutions are not considered. We know of no Zubov equation for systems with state-triggered jumps. The hybrid systems in \cite{Rozgonyi} have piecewise defined continuous vector fields and no jumps, and Meng and Liu \cite{MengLiu} characterise reach-avoid-stay properties of hybrid inclusions by smooth functions without a prescribed cost.

\emph{Costs of hybrid systems.} Ferrante and Sanfelice \cite{FS} showed that functions that satisfy the two inequalities in \eqref{eq:zubov} bound the cost of the solutions of a hybrid inclusion; see \cite{LS} for games and \cite{MLS} for bounds with neural networks. These results are sufficient conditions, and conditions under which such functions exist were not available \cite[Rem.~4.5]{LS}. Theorem~\ref{thm:main} is a converse.
In the language of dissipativity, $V$ is the available storage for the supply rates $-\alpha$ and $-\beta$ \cite{Willems,HCK}. Existence of optimal solutions on hybrid time domains is studied in \cite{GoebelOpt,AltinSanfelice}.
For hybrid control problems the value function solves quasi-variational inequalities \cite{BBM}. It is their only continuous solution under transversality conditions \cite{BDR}. Discontinuous value functions are characterised by Galbraith and Vinter \cite{GalbraithVinter} as the only lower semicontinuous solution if one may jump everywhere, at a cost bounded from below and on a finite horizon, and by Zhang and James \cite{ZJ}, for a discounted cost and a transversal forced jump set, up to an interval between a largest subsolution and a smallest supersolution. Semicontinuous solutions of Hamilton--Jacobi inequalities for impulse differential inclusions go back to Aubin \cite{Aubin}. Cr\"uck \cite{Cruck} proved that the minimal time to a target, with costs of resets that are never forced, is the smallest positive lower semicontinuous supersolution. In all these results the flow is Lipschitz, except in \cite{Aubin}.
That $W$ is the largest upper semicontinuous subsolution is in this tradition (for $1-W=\inf_\phi e^{-J(\phi)}$ it is the statement of \cite{Cruck}); that there is no gap between $W$ and the supersolutions that are locally Lipschitz outside $E$ is the main point of Theorem~\ref{thm:main}.
That the optimal cost is the envelope of smooth subsolutions is known for control systems without jumps \cite{Vinter,Kamoutsi}, and for hybrid automata with disjoint guards that are crossed transversally, without Zeno behaviour and on a finite horizon \cite{ZMV,MillerSznaier}. We need none of these assumptions, and the jumps can be set-valued.

\emph{Converse Lyapunov theorems.} Smooth Lyapunov functions on the DOA of a compact set exist for all systems considered here \cite{CTG1,CTG2}, and by a result of Goebel and Teel \cite{GoebelTeel} there is, for systems with complete solutions, a smooth function on $\RR^n$ with values in $[0,1]$ that is $0$ exactly on the attractor and $1$ exactly outside its DOA. These functions characterise the DOA, too, but their decrease is not tied to a given cost.
To use the cost as an additional state is standard \cite{Aubin}. Converse theorems are applied to augmented systems in \cite{GSTinv}, and Minguzzi \cite{Minguzzi} represents a distance by smooth functions on a product space, from which he returns by a level set. Our lift is multiplicative, and the return by integration over $y$ is Rosier's construction of homogeneous Lyapunov functions \cite{Rosier} for the dilation $(x,y)\mapsto(x,\lambda y)$. To our knowledge the combination is new.

\emph{Unknown attractors.} Certificates with two levels, as we use them for enclosures, are due to Verdier and Mazo \cite{VerdierMazo}, who synthesise controllers with them; see also \cite{ForniTeel}. That a compact set that all solutions enter contains an attractor is known \GST{Cor.~7.7}, \cite{CGST}. Sublevel sets of Lyapunov functions were used as targets of a Zubov equation in \cite{CGWsets}. We show in addition that $\{W<1\}$ is the DOA of the attractor inside, and that then no condition on the decay of the cost is needed.

\section{Preliminaries}\label{sec:prelim}

\subsection{Hybrid inclusions}
We use the terminology of \cite{GST}. The data $(C,F,D,G)$ of \eqref{eq:H} satisfy the \emph{hybrid basic conditions} throughout: $C,D\subset\RR^n$ are closed; $F:\RR^n\toto\RR^n$ is outer semicontinuous and locally bounded relative to $C$, with nonempty convex values on $C$; $G:\RR^n\toto\RR^n$ is outer semicontinuous and locally bounded
relative to $D$, with nonempty values on $D$. We set $F(x)=\emptyset$ for $x\notin C$ and $G(x)=\emptyset$ for $x\notin D$. Solutions $\phi$ are defined on hybrid time domains, start in $C\cup D$, and are maximal if they cannot be extended, and complete if $\dom\phi$ is unbounded. If $(t,j)\in\dom\phi$ and $\psi$ is a solution from $\phi(t,j)$, then $\phi$ up to $(t,j)$ followed by $\psi$ is a solution (\emph{concatenation}). $\BB$ is the closed unit
ball and $|x|_S$ the distance of $x$ from $S$.

For a nonempty compact set $E$ the \emph{domain of attraction} $\cD(E)$ is the set of all $x\in\RR^n$ such that every maximal solution from $x$ is bounded and, if it is complete, converges to $E$. Points without solutions belong to $\cD(E)$. $E$ is \emph{(locally) pre-asymptotically stable} (pAS) if for every $\eps>0$ there is a $\delta>0$ such that solutions from $E+\delta\BB$ stay in $E+\eps\BB$, and $\cD(E)$ contains a neighbourhood of $E$. We use the following facts.
\begin{enumerate}[label=(F\arabic*)]
 \item\label{F:unif} Let $E$ be compact and pAS. Then $\cD(E)$ is open, solutions from $\cD(E)$ stay in $\cD(E)$, and solutions from $E$ stay in $E$. If $K\subset\cD(E)$ is compact, the points of all solutions from $K$ lie in a compact subset of $\cD(E)$, and for every $r>0$ there is a $T$ such that $|\phi(t,j)|_E\le r$ for all solutions $\phi$ from $K$ and all $(t,j)\in\dom\phi$ with $t+j\ge T$ \GST{Prop.~7.4, Lemma~7.8}.
 \item\label{F:comp} Let $\phi_i$ be solutions with $\phi_i(0,0)\to x$ that are bounded uniformly in $i$ for $t+j\le\tau$, for every $\tau$. Then a subsequence converges graphically to a solution $\phi$ from $x$. If $(t_i,j_i)\in\dom\phi_i$ is a bounded sequence, then along a further subsequence $(t_i,j_i)\to(t,j)\in\dom\phi$ and $\phi_i(t_i,j_i)\to\phi(t,j)$ \GST{Thms.~6.1, 6.8}.
 \item\label{F:lyap} Let $E$ be compact and pAS, and let $O$ be open with $E\subset O\subset\cD(E)$ such that solutions from $O$ stay in $O$. Then there is a smooth function $L:O\to[0,\infty)$ with $\{L=0\}=E$ and compact sublevel sets such that $\inner{\nabla L(x)}f\le-L(x)$ for $x\in C\cap O$, $f\in F(x)$, and $g\in O$, $L(g)\le e^{-1}L(x)$ for $x\in D\cap O$, $g\in G(x)$
 \cite[Thm.~3.13]{CTG2}.
\end{enumerate}

\subsection{Enclosures}\label{sec:encl}
The target $E$ of the Zubov equation can be any compact pAS set, for example an equilibrium. This section describes the case in which the attractor is not known.

\begin{definition}\label{def:encl}
 Let $E$ be nonempty, compact and pAS. $E$ is an \emph{enclosure} of the compact pAS set $\cA\ne\emptyset$ if $\cA\subset E$, $\cD(\cA)=\cD(E)$, and $\cA$ does not meet $\cl\bigl((C\cup D)\setminus E\bigr)$.
\end{definition}

So near $\cA$ all points where solutions can move belong to $E$. Every compact pAS set $\cA$ has arbitrarily small enclosures: take $\{L\le c\}$ with $L$ from \ref{F:lyap} and small $c>0$. The point is that $E$ can be found without $\cA$. Let $\Sigma\supset C\cup D\cup G(D)$ be closed; $\Sigma=\RR^n$ is always possible. Let $O$ be a bounded open set that the solutions should not leave, and let $b$ be
locally Lipschitz near $\cl O$, with Clarke's directional derivative $b^\circ(x;f)$, which is $\inner{\nabla b(x)}f$ for $b\in C^1$.

\begin{definition}[cf.~\cite{VerdierMazo}]\label{def:cert}
 $(b,c_0,c_1)$ with $c_0<c_1$ is an \emph{enclosure certificate} on $O$ if $E:=\{x\in\Sigma\cap O:b(x)\le c_0\}\ne\emptyset$ and
 \begin{enumerate}[label=(E\arabic*)]
  \item $b(x)>c_1$ for $x\in\Sigma\cap\partial O$;
  \item $b^\circ(x;f)<0$ for $x\in C\cap O$ with $c_0\le b(x)\le c_1$, $f\in F(x)$;
  \item $g\in O$ and $b(g)<\max\{c_0,b(x)\}$ for $x\in D\cap O$ with $b(x)\le c_1$, $g\in G(x)$.
 \end{enumerate}
 We write $E^+=\{x\in\Sigma\cap O:b(x)<c_1\}$.
\end{definition}

\begin{proposition}\label{prop:encl}
 Let $(b,c_0,c_1)$ be an enclosure certificate. Then:
 \begin{enumerate}
  \item There is an $m>0$ such that every solution $\phi$ from $E^+$ stays in $E^+$ and $b(\phi(t,j))\le\max\{c_0,b(\phi(0,0))-m(t+j)\}$ on $\dom\phi$. In particular, $\phi(t,j)\in E$ for $t+j\ge(c_1-c_0)/m$.
  \item $E$ is compact and pAS, and $E^+\subset\cD(E)$.
  \item If there is a complete solution from $E$, let $\As$ be the $\omega$-limit set $\Omega(E)$, that is, the set of all limits of $\phi_i(t_i,j_i)$ with solutions $\phi_i$ from $E$ and $t_i+j_i\to\infty$. $\As$ is nonempty, compact and pAS, and $E$ is an enclosure of $\As$. So $E^+\subset\cD(\As)=\cD(E)$.
 \end{enumerate}
\end{proposition}
\begin{proof}
 (i) is essentially known \cite{VerdierMazo}. By (E1) the sets of the $(x,f)$ in (E2) and of the $(x,g)$ in (E3) are compact, because $F,G$ are outer semicontinuous and locally bounded. As $b^\circ$ is upper semicontinuous, there is an $m>0$ with $b^\circ(x;f)\le-m$ in (E2) and $b(g)\le\max\{c_0,b(x)\}-m$ in (E3). Let $M=\max\{c_0,b(\phi(0,0))\}<c_1$. During a flow
 $\frac{d}{dt}b(\phi)\le b^\circ(\phi;\dot\phi)\le-m$ almost everywhere while $\phi\in O$ and $c_0\le b(\phi)\le c_1$; so $b(\phi)$ cannot rise above $M$, and $\phi$ cannot reach $\partial O$, where $b>c_1$. Jumps lead to points of $\Sigma\cap O$ and lower $b$ by at least $m$, or lead to values at most $c_0-m$.

 (ii) $E$ is compact by (E1). A neighbourhood of $E$ in $\Sigma$ is contained in $E^+$, solutions start in $C\cup D\subset\Sigma$, and by (i) they are in $E$ after a uniform time and solutions from $E$ stay in $E$. So $E$ is pAS by \GST{Prop.~7.5}.

 (iii) $\As\subset E$ by (i), and $\As\neq\emptyset$ by assumption. Let $K=E+r\BB$ with $r>0$ so small that $K\cap(C\cup D)\subset E^+$. By (i), solutions from $K$ are in $E$ after a uniform time, so $\Omega(K)=\Omega(E)=\As$ lies in the interior of $K$. (For $\Sigma\ne\RR^n$, $E$ itself need not be a neighbourhood of $\As$.) By \GST{Cor.~7.7}, applied to $K$, see also \cite{CGST}, $\As$ is pAS and its DOA contains $K$; since solutions from $\cD(E)$ enter $K$ or end, $\cD(E)=\cD(\As)$. The strict inequalities in (E2) and (E3) hold with a margin, so $(b,c_0-\eps,c_1)$ satisfies (E1)--(E3) for small $\eps>0$, and (i) for this triple gives $b\le c_0-\eps$ on $\As$. As $\As\subset O$ and $C\cup D\subset\Sigma$,
 points of $C\cup D$ close to $\As$ are in $E$.
\end{proof}

A certificate does not say what $\As$ is; it may consist of several smaller attractors and solutions that connect them. Everything below is about its DOA.

\section{The Maximal Cost}\label{sec:value}

In the rest of the paper $E$ is a nonempty compact pAS set, called the \emph{target}. The costs are continuous functions $\alpha,\beta:\RR^n\to[0,\infty)$. For a solution $\phi$ and $(t,j)\in\dom\phi$ let $J_{(t,j)}(\phi)$ be the integral of $\alpha(\phi)$ over the flow up to $(t,j)$ plus the sum of $\beta(\phi(t_i,i-1))$ over the jumps
at $(t_i,i-1)\to(t_i,i)$, $i\le j$. Let $J(\phi)=\sup_{\dom\phi}J_{(t,j)}(\phi)$ and
\begin{equation}\label{eq:V}
 V(x)=\sup_{\phi}J(\phi)\in[0,\infty],\qquad W(x)=1-e^{-V(x)}\in[0,1],
\end{equation}
where the supremum is taken over all solutions from $x$, and $V(x)=0$ if there is none.

\begin{assumption}\label{ass:cost}
 \begin{enumerate}[label=(C\arabic*)]
  \item $\{\alpha=0\}=\{\beta=0\}=E$.
  \item For every $\eps>0$ there is a $c_\eps>0$ such that $\alpha(x)\ge c_\eps(1+|f|)$ for $x\in C$, $f\in F(x)$, and $\beta(x)\ge c_\eps$ for $x\in D$, whenever $|x|_E\ge\eps$.
  \item $V(x)\to0$ as $|x|_E\to0$.
 \end{enumerate}
\end{assumption}

These conditions have predecessors for differential equations \cite{Zubov,CGWcontrol}. On bounded sets (C2) follows from (C1); it matters at infinity, where it gives infinite cost to solutions that escape in finite time. For $\dot x=-x+x^3$ and $\alpha(x)=|x|$, for example, $V(2)=\frac12\log3$, although solutions from $2$ escape. (C3) says that the costs vanish fast enough at $E$ compared with the speed of convergence. For $\dot x=-x^3$ and $E=\{0\}$, a cost that is $|x|$ near $0$ gives $V(x)=\infty$ for $x\ne0$, because $\int_0s^{-2}ds=\infty$; the cost $\alpha(x)=|x|^3(1+|x|)$ gives $V(x)=|x|+\frac12|x|^2$. For enclosures there is no such restriction.

\begin{proposition}\label{prop:costs}
 Let $M:\RR^n\to[0,\infty)$ be continuous with $M(x)\ge|f|$ for $x\in C$, $f\in F(x)$. (Such a function exists, because $C$ is closed and $F$ is locally bounded.)
 \begin{enumerate}
  \item If $E$ is an enclosure, (C1) and (C2) imply (C3). For example, $\alpha(x)=|x|_E(1+M(x))$, $\beta(x)=|x|_E$ satisfy Assumption~\ref{ass:cost}.
  \item For every nonempty compact pAS set $E$ there are costs that satisfy Assumption~\ref{ass:cost}: with $L$ from \ref{F:lyap} for $O=\cD(E)$ take $\beta=\min\{L,1\}$ on $\cD(E)$, $\beta=1$ elsewhere, and $\alpha=\beta(1+M)$.
 \end{enumerate}
\end{proposition}
\begin{proof}
 (i) Let $E$ be an enclosure of $\cA$, and let $r>0$ be such that $(C\cup D)\cap(\cA+r\BB)\subset E$. By \ref{F:unif} for $\cA$ and a compact neighbourhood $K\subset\cD(E)$ of $E$ there is a $T$ such that solutions from $K$ are in $\cA+r\BB$ for $t+j\ge T$, and then they have no further cost. Let $\eps>0$. For $x$ close to $E$ solutions from $x$ stay in $E+\eps\BB$, so $V(x)\le(T+1)\max_{E+\eps\BB}(\alpha+\beta)$, which tends to $0$ with $\eps$.
 (ii) (C1) and (C2) are clear, and $\alpha,\beta$ are continuous since $L\to\infty$ at the boundary of $\cD(E)$. Along solutions $\phi$ from $x\in\cD(E)$, $L(\phi(t,j))\le L(x)e^{-(t+j)}$. So for $x$ close to $E$, $J(\phi)\le L(x)\bigl(1+\max_KM+\sum_{j\ge0}e^{-j}\bigr)$ with a compact set $K$ that contains $\phi$.
\end{proof}

\subsection{The lifted system}
Let $\hat\alpha,\hat\beta:\RR^n\to\RR$ be continuous. They will be costs, or costs minus a small function, so they may be negative. $I^{\hat\alpha,\hat\beta}_{(t,j)}(\phi)$ is defined like $J_{(t,j)}(\phi)$, with $\hat\alpha,\hat\beta$ in place of $\alpha,\beta$. The \emph{lifted system} $\cH^{\hat\alpha,\hat\beta}$ on $\RR^{n+1}$ has one more state $y\in\RR$ that carries the exponential of the cost:
\begin{equation}\label{eq:lift}
\begin{aligned}
 (x,y)&\in C\times\RR:&\dot x&\in F(x),&\dot y&=\hat\alpha(x)y;\\
 (x,y)&\in D\times\RR:& x^+&\in G(x),& y^+&=e^{\hat\beta(x)}y.
\end{aligned}
\end{equation}
It satisfies the hybrid basic conditions. Its solutions are the arcs $\bigl(\phi,\,y_0e^{I^{\hat\alpha,\hat\beta}(\phi)}\bigr)$ with a solution $\phi$ of \eqref{eq:H} and $y_0\in\RR$. Hence limits of costs are covered by \ref{F:comp}, and no separate argument is needed.

\begin{theorem}\label{thm:V}
 Let Assumption~\ref{ass:cost} hold.
 \begin{enumerate}
  \item $\cD(E)=\{V<\infty\}=\{W<1\}$, and $W=0$ on $E$.
  \item $V$ is bounded on compact subsets of $\cD(E)$, and $V,W$ are upper semicontinuous on $\RR^n$.
  \item From every $x\in C\cup D$ there is a solution $\phi$ with $J(\phi)=V(x)$, called a maximiser.
  \item For every solution $\phi$ from $x$ and $(t,j)\in\dom\phi$
  \begin{equation}\label{eq:DPP}
   1-W(x)\le e^{-J_{(t,j)}(\phi)}\bigl(1-W(\phi(t,j))\bigr),
  \end{equation}
  with equality for all $(t,j)\in\dom\phi$ if $\phi$ is a maximiser.
 \end{enumerate}
\end{theorem}
\begin{proof}
 \emph{Points outside $\cD(E)$.} Let $\phi$ be a maximal solution from $x\notin\cD(E)$ that is unbounded, or complete without converging to $E$. We show $J(\phi)=\infty$. If $\phi$ is complete, there are $\eps\in(0,1]$ and $(t_k,j_k)\in\dom\phi$ with $|\phi(t_k,j_k)|_E\ge2\eps$ and $t_{k+1}+j_{k+1}>t_k+j_k+2$. Let $P_k$ be the part of $\phi$ from $(t_k,j_k)$ on that consists of a flow of length one, or of a shorter flow and the
 following jump. These parts do not overlap. If $|\phi|_E\ge\eps$ on $P_k$ before the jump, $P_k$ costs at least $c_\eps$ by (C2). Otherwise $\phi$ flows from $\{|x|_E\ge2\eps\}$ to $\{|x|_E=\eps\}$, which costs at least $c_\eps\int|\dot\phi|dt\ge c_\eps\eps$. So $J(\phi)=\infty$. If $\phi$ is not complete, it is unbounded on its last, bounded interval of flow, and $J(\phi)\ge c_\eps\int|\dot\phi|dt=\infty$ with $\eps=1$, where the integral extends over the
 times with $|\phi|_E\ge1$.

 \emph{Bounds.} Let $K\subset\cD(E)$ be compact and $\eta>0$. By (C3) there is an $r>0$ with $V\le\eta$ on $E+r\BB$, and by \ref{F:unif} there are a compact set $K_1$ and a $T$ such that solutions from $K$ stay in $K_1$, and in $E+r\BB$ for $t+j\ge T$. The first point of $\dom\phi$ with $t+j\ge T$ satisfies $t+j<T+1$. So for every solution $\phi$ from $K$ there is a $(t,j)\in\dom\phi$ with $t+j\le T+1$ and
 \begin{equation}\label{eq:tail}
  J(\phi)\le J_{(t,j)}(\phi)+\eta\le(T+1)\max_{K_1}(\alpha+\beta)+\eta.
 \end{equation}
 This proves (i); note that solutions from $E$ stay in $E$.

 \emph{Upper semicontinuity and maximisers.} Outside $\cD(E)$, $V=\infty$, and the solution $\phi$ above is a maximiser. If $V(x)=0$, every solution from $x$ is one. Let $x_i\to x\in\cD(E)$ and let $V(x_i)$ converge to $\ell>0$. Choose solutions $\phi_i$ from $x_i$ with $J(\phi_i)\ge V(x_i)-1/i$. The solutions $(\phi_i,y_i)$ of $\cH^{\alpha,\beta}$ with $y_i(0,0)=1$ are uniformly bounded by \eqref{eq:tail}, so by \ref{F:comp} a subsequence converges graphically to a solution $(\phi,y)$ from $(x,1)$. For $\eta>0$ let
 $(t_i,j_i)$ be as in \eqref{eq:tail}. Along a further subsequence $y_i(t_i,j_i)\to y(t,j)$, that is, $J_{(t_i,j_i)}(\phi_i)\to J_{(t,j)}(\phi)$. So $\ell\le J_{(t,j)}(\phi)+\eta\le J(\phi)+\eta$. As $\phi$ does not depend on $\eta$, $\ell\le J(\phi)\le V(x)$. This is (ii), and with $x_i=x$ it is (iii).

 (iv) follows by concatenation; for a maximiser, $V(x)=J(\phi)\le J_{(t,j)}(\phi)+V(\phi(t,j))$.
\end{proof}

\section{The Zubov Equation}\label{sec:zubov}

\begin{example}\label{ex:disc}
 Let $n=1$, $C=[-2,2]$, $F(x)=\{-x\}$, $D=\{2\}$, $G(2)=\{1\}$, $E=\{0\}$, $\alpha(x)=\frac12|x|$ and $\beta(x)=|x|$. Then $V(x)=\frac12|x|$ on $C\setminus\{2\}$, but $V(2)=\beta(2)+V(1)=\frac52$. So $W$ is not continuous (Fig.~\ref{fig:lift}(a)). In higher dimensions this happens, for example, along flows that touch $D$ without crossing it.
\end{example}

Hence \eqref{eq:zubov} needs a notion of solution. We use upper semicontinuous subsolutions in the viscosity sense, and continuous supersolutions that are locally Lipschitz outside $E$, because the latter can be learned and verified. As in (E2), $w^\circ$ is Clarke's directional derivative.

\begin{definition}\label{def:sol}
 (a) A \emph{subsolution} of \eqref{eq:zubov} is an upper semicontinuous function $w:\RR^n\to(-\infty,1]$ with $w\le0$ on $E$ such that at every $x\notin E$ with $w(x)>0$ one of the following holds:
 \begin{itemize}
  \item[(J)] $x\in D$, and $1-w(x)\ge e^{-\beta(x)}(1-w(g))$ for some $g\in G(x)$;
  \item[(F)] $x\in C$, and for every $C^1$ function $\psi$ for which the restriction of $w-\psi$ to $C$ has a local maximum at $x$ there is an $f\in F(x)$ with $\inner{\nabla\psi(x)}f\ge-\alpha(x)(1-w(x))$.
 \end{itemize}
 (b) A \emph{supersolution} of \eqref{eq:zubov} is a continuous function $w:\RR^n\to[0,1]$ that is locally Lipschitz on $\RR^n\setminus E$ and satisfies
 \begin{align}
  w^\circ(x;f)&\le-\alpha(x)(1-w(x)),&&\!x\in C\setminus E,\,f\in F(x),\label{eq:supF}\\
  1-w(x)&\le e^{-\beta(x)}(1-w(g)),&&\!x\in D\setminus E,\,g\in G(x).\label{eq:supJ}
 \end{align}
 $\cS$ is the set of all supersolutions, and $\cS^\infty$ is the set of those that are smooth on $\RR^n$.
\end{definition}

A supersolution makes both expressions in \eqref{eq:zubov} nonpositive outside $E$, a subsolution makes one of them nonnegative.

\begin{theorem}\label{thm:main}
 Let the hybrid basic conditions and Assumption~\ref{ass:cost} hold.
 \begin{enumerate}
  \item $W$ is a subsolution of \eqref{eq:zubov}, and $w\le W$ for every subsolution $w$.
  \item $w\ge W$ for every supersolution $w$. So $\{w<1\}\subset\cD(E)$.
  \item $W(x)=\inf_{w\in\cS}w(x)$ for all $x\in\RR^n$. If $E$ is an enclosure, then $W(x)=\inf_{w\in\cS^\infty}w(x)$ for all $x\in\RR^n$.
 \end{enumerate}
\end{theorem}

So $W$ is the only function that is both a subsolution and an infimum of supersolutions. By (ii), every supersolution gives a certified part of the DOA, and by (iii) no part of the DOA is out of reach. If $E$ is not an enclosure, smoothness on all of $\RR^n$ cannot be expected: for $\dot x=-x$, $E=\{0\}$ and $\alpha(x)=|x|$, a supersolution $w$ that is differentiable at $0$ satisfies
$1-w(0)\le w'(0)\le-(1-w(0))$, so $w(0)=1$ and then $w\equiv1$. In practice one verifies the inequalities outside a compact neighbourhood $N$ of $E$ that is known to belong to the DOA, for example from a linearisation. This changes little.

\begin{corollary}\label{cor:N}
 Let $N\subset\cD(E)$ be a compact neighbourhood of $E$ and $\eta_N=\max_NV$. By (C3), $\eta_N\to0$ as $N$ shrinks to $E$.
 \begin{enumerate}
  \item If $w:\RR^n\to[0,1]$ is continuous, locally Lipschitz outside $N$, and satisfies \eqref{eq:supF} and \eqref{eq:supJ} for $x\notin N$ only, then $1-w\le e^{\eta_N}(1-W)$. So $\{w<1\}\subset\cD(E)$.
  \item For every compact $K\subset\cD(E)$ there is a smooth $w$ as in (i) such that $K\subset\{w<1\}$ and $\cl\{w<1\}$ is a compact subset of $\cD(E)$.
 \end{enumerate}
\end{corollary}

For an enclosure nothing has to be known about a neighbourhood of the attractor: the certificate of Section~\ref{sec:encl} takes its place. In both cases the equation is the same.

\begin{remark}
 (a) For $D=\emptyset$, $C=\RR^n$ and single-valued $F$, $W$ is Zubov's function, and for perturbed differential equations it is the function of \cite{CGW}. If the data are smooth and $E$ is an exponentially stable equilibrium, $W$ is itself $C^1$ in the DOA \cite{LMFZ}; Theorem~\ref{thm:main} is of interest when it is not. For $C=\emptyset$, \eqref{eq:zubov} is the equation $W=\max_{g}[1-e^{-\beta}(1-W(g))]$ for difference inclusions; cf.~\cite{SFL}.
 (b) Where $w<1$, $U=-\log(1-w)$ turns \eqref{eq:supF} and \eqref{eq:supJ} into $U^\circ(x;f)\le-\alpha(x)$ and $U(g)\le U(x)-\beta(x)$. So $V$ is the infimum of all functions with the prescribed decrease $\alpha$ along flows and $\beta$ at jumps.
 (c) $V$ can be bounded near the boundary of $\cD(E)$: for $C=[-2,2]$, $F(x)=\{-x\}$, $D=\{|x|\ge2\}$, $G(x)=\{x\}$ and $\alpha(x)=|x|$ we have $\cD(\{0\})=(-2,2)$ and $V(x)=|x|$ there. So $W$ jumps to $1$ at $\pm2$.
\end{remark}

\subsection{The lifting lemma}

\begin{lemma}\label{lem:lift}
 Let $\cA$ be a nonempty compact pAS set, and let $\hat\alpha,\hat\beta:\RR^n\to\RR$ be continuous and negative on $\cA$. For $x\in\cD(\cA)$ let $Q(x)$ be the infimum of $1$ and of all $e^{-I^{\hat\alpha,\hat\beta}_{(t,j)}(\phi)}$, where $\phi$ is a solution from $x$ and $(t,j)\in\dom\phi$, and let $Q=0$ outside $\cD(\cA)$. Then $Q$ is lower semicontinuous on $\RR^n$ and positive on $\cD(\cA)$. There are smooth functions $q_k:\RR^n\to[0,1]$, $k\in\NN$, with compact support in $\cD(\cA)$, such that
 $q_k(x)$ increases to $Q(x)$ for every $x\in\RR^n$, and
 \begin{align}
  \inner{\nabla q_k(x)}f&\ge \hat\alpha(x)q_k(x),&&x\in C,\ f\in F(x),\label{eq:qF}\\
  q_k(g)&\ge e^{\hat\beta(x)}q_k(x),&&x\in D,\ g\in G(x).\label{eq:qJ}
 \end{align}
\end{lemma}
\begin{proof}
 \emph{1) Properties of $Q$.} Let $r,\kappa>0$ be such that $\cA+r\BB\subset\cD(\cA)$ and $\hat\alpha,\hat\beta\le-\kappa$ on $\cA+r\BB$. Let $K\subset\cD(\cA)$ be compact, and choose $K_1$ and $T$ by \ref{F:unif}, such that solutions from $K$ stay in the compact set $K_1$ and are in $\cA+r\BB$ for $t+j\ge T$. From then on $I^{\hat\alpha,\hat\beta}$ is nonincreasing. So for $x\in K$ the infimum $Q(x)$ does not change if only $(t,j)$ with $t+j\le T+1$ are used, and $Q\ge e^{-M}$ on $K$,
 $M=(T+1)\max_{K_1}(|\hat\alpha|+|\hat\beta|)$.

 To prove that $Q$ is lower semicontinuous at $x\in\cD(\cA)$, let $x_i\to x$, $x_i\in K$ for a compact neighbourhood $K$ of $x$, and $Q(x_i)\to\ell<1$. There are solutions $\phi_i$ from $x_i$ and $(t_i,j_i)\in\dom\phi_i$ with $t_i+j_i\le T+1$ and $e^{-I_i}\to\ell$, $I_i=I^{\hat\alpha,\hat\beta}_{(t_i,j_i)}(\phi_i)$. By \ref{F:comp}, applied to the solutions $(\phi_i,y_i)$ of $\cH^{\hat\alpha,\hat\beta}$ with $y_i(0,0)=1$, along a subsequence $e^{I_i}=y_i(t_i,j_i)$ converges to $y(t,j)$
 for a solution $(\phi,y)$ from $(x,1)$. Hence $Q(x)\le1/y(t,j)=\ell$.

 \emph{2) The lifted system.} $\hat\cA=\cA\times\{0\}$ is pAS for $\cH^{\hat\alpha,\hat\beta}$, and its DOA contains $\cD(\cA)\times\RR$. Indeed, solutions of \eqref{eq:H} from points close to $\cA$ stay in $\cA+\eps\BB$, $\eps\le r$, and then $|y(t,j)|\le|y(0,0)|e^{-\kappa(t+j)}$. If $x\in\cD(\cA)$, a complete solution from $x$ is in $\cA+r\BB$ after some time, and then $y$ tends to $0$. If a maximal solution $\phi$ from $x$ is not complete, then $\phi$ and $\dom\phi$ are bounded, so $y$ is bounded.

 Consider the set
 \[
  O=\{(x,y):x\in\cD(\cA),\ |y|<Q(x)\}.
 \]
 It is open, because $Q$ is lower semicontinuous. It contains $\hat\cA$, since $Q>0$ on $\cA$, and it is contained in the DOA of $\hat\cA$. Solutions of $\cH^{\hat\alpha,\hat\beta}$ from $O$ stay in $O$: for a solution $\phi$ of \eqref{eq:H} from $x\in\cD(\cA)$ and $(t,j)\in\dom\phi$, concatenation gives $Q(x)\le e^{-I}Q(\phi(t,j))$ with $I=I^{\hat\alpha,\hat\beta}_{(t,j)}(\phi)$, so that $|y|<Q(x)$ implies $|y|e^{I}<Q(\phi(t,j))$.

 \emph{3) Cutting off.} By \ref{F:lyap}, applied to $\cH^{\hat\alpha,\hat\beta}$, $\hat\cA$ and $O$, there is a smooth $\Lambda:O\to[0,\infty)$ with compact sublevel sets that does not increase along flows and jumps of $\cH^{\hat\alpha,\hat\beta}$ from points of $O$. Let $h:\RR\to[0,1]$ be smooth and nonincreasing, $h=1$ on $(-\infty,0]$, $h=0$ on $[1,\infty)$, and let $p_k=h(\Lambda-k)$ on $O$, $p_k=0$ elsewhere. Then $p_k$ is smooth on $\RR^{n+1}$, its support is a compact subset of $O$, $p_k$ increases to the indicator function
 of $O$, and for all $y\in\RR$
 \begin{align}
  \inner{\nabla_xp_k(x,y)}f+\hat\alpha(x)y\,\partial_yp_k(x,y)&\ge0,\label{eq:pF}\\
  p_k(g,e^{\hat\beta(x)}y)&\ge p_k(x,y),\label{eq:pJ}
 \end{align}
 for $x\in C$, $f\in F(x)$ and for $x\in D$, $g\in G(x)$, respectively.

 \emph{4) Integrating out.} Let $q_k(x)=\frac12\int_\RR p_k(x,y)\,dy$. This function is smooth and has compact support in $\cD(\cA)$. For $k\to\infty$ it increases to $\frac12\int_{-Q(x)}^{Q(x)}dy=Q(x)$. We integrate \eqref{eq:pF} over $y$. Since $\int y\,\partial_yp_k\,dy=-\int p_k\,dy$, this is \eqref{eq:qF}. Finally, with $z=e^{\hat\beta(x)}y$ and \eqref{eq:pJ},
 \[
  q_k(g)=\frac12\int p_k(g,z)\,dz=\frac{e^{\hat\beta(x)}}2\int p_k(g,e^{\hat\beta(x)}y)\,dy,
 \]
 which is at least $e^{\hat\beta(x)}q_k(x)$.
\end{proof}

The set $O$ is shown in Fig.~\ref{fig:lift}(b). The lemma uses that \eqref{eq:supF} and \eqref{eq:supJ} are linear in $1-w$: scaling of $y$ is a symmetry of the lifted system, and integration over $y$ turns an arbitrary Lyapunov function into one that respects this symmetry.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figs/lift.pdf}
\caption{Example~\ref{ex:disc}. (a) $W$ (blue) and three supersolutions (orange), which decrease to $W$ at every point. (b) The lifted system \eqref{eq:lift} for $\hat\alpha=\alpha$, $\hat\beta=\beta$: solutions stay in the shaded set; at $x=2$ only the short blue segment belongs to it. Dashed: a jump.}\label{fig:lift}
\end{figure}

\subsection{Proof of Theorem \ref{thm:main}}

\emph{(ii).} Let $w$ be a supersolution, $x\notin E$, $w(x)<1$, let $\phi$ be a solution from $x$ and $u(t,j)=1-w(\phi(t,j))\le1$. As long as $\phi$ is outside $E$, $\frac d{dt}w(\phi)\le w^\circ(\phi;\dot\phi)$ and \eqref{eq:supF} give $\dot u\ge\alpha(\phi)u$ for almost all times of flow, and \eqref{eq:supJ} gives $u(t,j+1)\ge e^{\beta(\phi(t,j))}u(t,j)$. So
\begin{equation}\label{eq:growth}
 1\ge u(t,j)\ge e^{J_{(t,j)}(\phi)}(1-w(x))
\end{equation}
for all $(t,j)\in\dom\phi$ up to the first point at which $\phi$ is in $E$, if it exists. From there on the cost does not grow. Hence $J(\phi)\le-\log(1-w(x))$ for every $\phi$, that is, $W(x)\le w(x)$. On $E$, $W=0\le w$.

\emph{(iii).} Let $\delta,\eps\in(0,1)$. Below, Lemma~\ref{lem:lift} is applied with $\hat\alpha=(1+\delta)\alpha-s$ and $\hat\beta=(1+\delta)\beta-s$, where $s:\RR^n\to[0,1]$ is continuous. Since $I^{\hat\alpha,\hat\beta}_{(t,j)}\le(1+\delta)J_{(t,j)}$,
\begin{equation}\label{eq:Qlow}
 Q\ge e^{-(1+\delta)V}\quad\text{on }\cD(E).
\end{equation}

If $E$ is an enclosure of $\cA$, let $s>0$ on $\cA$ and $s=0$ on $(C\cup D)\setminus E$, which is possible by Definition~\ref{def:encl}, and use the lemma for $\cA$. Then $w_k=1-q_k\in\cS^\infty$, and $\lim_kw_k=1-Q\le1-e^{-(1+\delta)V}$. For $\delta\to0$ the right-hand side tends to $W$.

In general, let $L$ be the function in \ref{F:lyap} for $O=\cD(E)$, let $h$ be as in step 3 of the proof of Lemma~\ref{lem:lift}, and $\theta_j=1-2^{-j}\eps$ for $j\ge0$. By (C3) there are compact neighbourhoods $N_0\supset N_1\supset\dots$ of $E$ in $\cD(E)$ that shrink to $E$, with $e^{-2V}>\theta_j/\theta_{j+1}$ on $N_j$. Let $\lambda_{j+1}=1/\max_{N_j}L$, so $\lambda_j\to\infty$. For every $j\ge0$ use the lemma for $\cA=E$ with
a function $s_j$ in place of $s$ that is positive on $E$ and zero outside $N_j$. By \eqref{eq:Qlow}, compactness and monotonicity, one of the functions it provides, now called $q_j$, satisfies $q_j>\theta_{j-1}/\theta_j$ on $N_{j-1}$ (if $j\ge1$). Let
\begin{equation}\label{eq:glue}
 R_0=\theta_0q_0,\quad R_j=\theta_jq_j\,h(\lambda_jL-1)\ (j\ge1),\quad q=\sup_{j\ge0}R_j,
\end{equation}
with $R_j=0$ outside $\cD(E)$. The functions $R_j$ are smooth, and $R_j=0$ where $L\ge2/\lambda_j$. So near every point outside $E$ only finitely many of them are not zero, and $q$ is locally Lipschitz there. On $N_j$ we have $h(\lambda_{j+1}L-1)=1$ and thus
\begin{equation}\label{eq:active}
 R_{j+1}>\theta_j\ge\max\{R_0,\dots,R_j\}\quad\text{on }N_j.
\end{equation}
Hence $\theta_j<q\le1$ on $N_j$, $q=1$ on $E$, and $q$ is continuous. Now let $x\notin E$ and $q(x)=R_j(x)>0$. By \eqref{eq:active}, $x\notin N_j$, so $s_j(x)=0$. As $L$ does not increase along solutions, \eqref{eq:qF} and \eqref{eq:qJ} give
$\inner{\nabla R_j(x)}f\ge\alpha(x)R_j(x)$ if $x\in C$, and $q(g)\ge R_j(g)\ge e^{\beta(x)}q(x)$ if $x\in D$. The first inequality holds for all $j$ with $R_j(x)=q(x)$, and Clarke's generalised gradient of the maximum $q$ at $x$ is the convex hull of these $\nabla R_j(x)$ \cite{Clarke}. If $q(x)=0$, all $\nabla R_j(x)$ are zero. So $w=1-q$ is a supersolution. Finally, $w\le1-(1-\eps)q_0$, and $q_0$ can be any of the
functions that increase to $Q\ge e^{-(1+\delta)V}$. So $\inf_{\cS}w(x)\le1-(1-\eps)e^{-(1+\delta)V(x)}$, and $\delta,\eps\to0$ gives (iii).

\emph{(i), $W$ is a subsolution.} $W$ is upper semicontinuous with $W\le1$, and $W=0$ on $E$. Let $x\notin E$, $W(x)>0$, and let $\phi$ be a maximiser from $x$; it is not trivial. If $\phi$ jumps at $(0,0)$, equality in \eqref{eq:DPP} at $(0,1)$ is (J). Otherwise $\phi$ flows in $C$ on some interval $[0,\tau]$, and by equality in \eqref{eq:DPP}
\begin{equation}\label{eq:quot}
 \frac{W(\phi(t,0))-W(x)}t=-\frac{e^{J_{(t,0)}(\phi)}-1}t(1-W(x)),
\end{equation}
which tends to $-\alpha(x)(1-W(x))$ as $t\downarrow0$. As $F$ is outer semicontinuous and locally bounded with convex values, there are $t_i\downarrow0$ with $(\phi(t_i,0)-x)/t_i\to f\in F(x)$. If $W-\psi$, restricted to $C$, has a local maximum at $x$, then \eqref{eq:quot} at $t=t_i$ is at most $(\psi(\phi(t_i,0))-\psi(x))/t_i\to\inner{\nabla\psi(x)}f$. This is (F).

\emph{(i), comparison.} Let $w$ be a subsolution. Outside $\cD(E)$, $w\le1=W$. Put $u=1-w$; $u\ge0$ is lower semicontinuous and $u\ge1$ on $E$. Let $c,\delta>0$, and let $q=q_k$ be one of the functions of Lemma~\ref{lem:lift} for $\cA=E$, $\hat\alpha=(1+\delta)\alpha-s$ and $\hat\beta=(1+\delta)\beta-s$, where $s:\RR^n\to[0,1]$ is continuous, positive on $E$, and zero outside the open neighbourhood $\{u>1-c\}$ of $E$. We claim that
\begin{equation}\label{eq:claim}
 u+c\ge q\quad\text{on }\RR^n .
\end{equation}
If this is false, then $\lambda=\inf\{(u+c)/q:q>0\}<1$. Since $u+c\ge c$ and $q$ is continuous with compact support, the infimum is attained at some $\bar x$ with $q(\bar x)>0$, and $\lambda>0$. So $u+c\ge\lambda q$ on $\RR^n$, with equality at $\bar x$. We have $u(\bar x)+c=\lambda q(\bar x)<1$. So $\bar x\notin E$, $w(\bar x)>0$, $s(\bar x)=0$, and $\alpha(\bar x),\beta(\bar x)>0$. If (J) holds at $\bar x$, then by \eqref{eq:qJ}
\begin{align*}
 \lambda q(\bar x)&=u(\bar x)+c\ge e^{-\beta(\bar x)}(u(g)+c)\\
 &\ge e^{-\beta(\bar x)}\lambda q(g)\ge e^{\delta\beta(\bar x)}\lambda q(\bar x)>\lambda q(\bar x),
\end{align*}
a contradiction. If (F) holds at $\bar x$, let $\psi=1+c-\lambda q$. Then $w-\psi=\lambda q-u-c\le0$ with equality at $\bar x$, so there is an $f\in F(\bar x)$ with
$-\lambda\inner{\nabla q(\bar x)}f\ge-\alpha(\bar x)u(\bar x)\ge-\alpha(\bar x)\lambda q(\bar x)$. But \eqref{eq:qF} gives $\inner{\nabla q(\bar x)}f\ge(1+\delta)\alpha(\bar x)q(\bar x)>\alpha(\bar x)q(\bar x)$, again a contradiction. This proves \eqref{eq:claim}. For $k\to\infty$ we obtain $u+c\ge Q\ge e^{-(1+\delta)V}$ on $\cD(E)$, and for $c,\delta\to0$, $u\ge e^{-V}$, that is, $w\le W$. \qed

\emph{Proof of Corollary~\ref{cor:N}.} (i) On $N$, $1-w\le1\le e^{\eta_N}e^{-V}$. For $x\notin N$, \eqref{eq:growth} holds up to the first point in $N$, from which on the cost is at most $\eta_N$; here $\eta_N<\infty$ by Theorem~\ref{thm:V}. (ii) Let $w_k=1-q_k$ with $q_k$ from Lemma~\ref{lem:lift} for $\cA=E$, $\hat\alpha=2\alpha-s$, $\hat\beta=2\beta-s$, $s>0$ on $E$ and $s=0$ outside $N$. These functions decrease to $1-Q<1$ on $\cD(E)$. So $w_k<1$ on $K$ for large $k$. \qed

\section{Consequences for Computation}\label{sec:comp}

\subsection{State constraints}
Often solutions have to stay in an open set $\mathcal X$, a bounded working set without unsafe states. Following \GST{Lemma~7.22}, let every point of $Z=\RR^n\setminus\mathcal X$ jump to itself, that is, replace $D$ by $D\cup Z$ and $G(x)$ by $G(x)\cup\{x\}$ for $x\in Z$. The new system satisfies the hybrid basic conditions. If
$E\subset\mathcal X$ is compact and pAS for \eqref{eq:H}, it is so for the new system, and its DOA is the set $\cD_{\mathcal X}(E)$ of all $x\in\mathcal X$ from which all solutions stay in $\mathcal X$, are bounded and, if complete, converge to $E$. Now let $V$ and $W$ belong to the new system. If Assumption~\ref{ass:cost} holds for \eqref{eq:H}, then (C1) and (C3) hold for the new system. (C2) may fail on $Z$, but it is used only to show $V=\infty$ outside the DOA, and on $Z$ this is clear since $\beta>0$ and solutions can stay there for ever. So all results hold with $\cD_{\mathcal X}(E)$ in place of $\cD(E)$, and a certificate on $O\subset\mathcal X$ proves that the constraint is respected. The constraint enters \eqref{eq:zubov} only through $W=1$ on $Z$.

\subsection{Neural networks}
The networks in the next theorem have the form $b(x)=\gamma_0+\sum_{i}\gamma_i\tanh(a_i\cdot x+d_i)$.

\begin{theorem}\label{thm:nn}
 Let Assumption~\ref{ass:cost} hold, let $K\subset\cD(E)$ be compact and let $\cU\subset\cD(E)$ be an open neighbourhood of $E$. Then there are numbers $0<c_0<c_1<1$ and a compact set $K'$ such that for every bounded open set $O\supset K'$ there is a neural network $b$ with one hidden layer with the following properties: $(b,c_0,c_1)$ is an enclosure certificate on $O$ for $\Sigma=\RR^n$,
 \[
  E\subset\{x\in O:b(x)\le c_0\}\subset\cU,\quad K\subset\{x\in O:b(x)<c_1\},
 \]
 and for all $x\in O$ with $c_0\le b(x)\le c_1$ the strict Zubov inequalities hold:
 \begin{align*}
  \inner{\nabla b(x)}f&<-\alpha(x)(1-b(x)),&&\!x\in C,\,f\in F(x),\\
  1-b(x)&<e^{-\beta(x)}(1-b(g)),&&\!x\in D,\,g\in G(x).
 \end{align*}
\end{theorem}
\begin{proof}
 Let $L$ be as in \ref{F:lyap} for $O=\cD(E)$. Let $\ell\in(0,\infty]$ be the infimum of $L$ on $\cD(E)\setminus\cU$ ($\ell=\infty$ if this set is empty) and $c_0=\frac12(1-e^{-\ell})$. By (C3) there is a compact neighbourhood $N\subset\cU$ of $E$ with $1-e^{-2V-L}\le c_0/4$ on $N$. As $V$ is bounded on $K$, there is a $c_1\in(c_0,1)$ with $1-e^{-2V-L}<c_1$ on $K$. Let $s:\RR^n\to[0,c_0/4]$ be continuous, $s>0$ on $E$ and $s=0$ outside $N$. Use Lemma~\ref{lem:lift} with
 $\cA=E$ and $2\alpha-s$, $2\beta-s$; then $Q\ge e^{-2V}$. Let $v=1-q_ke^{-L}$ on $\cD(E)$ and $v=1$ elsewhere. This function is smooth with values in $[0,1]$, and
 \begin{equation}\label{eq:v}
 \begin{aligned}
  \inner{\nabla v(x)}f&\le-(2\alpha(x)-s(x)+L(x))(1-v(x)),\\
  1-v(g)&\ge e^{2\beta(x)-s(x)}(1-v(x))
 \end{aligned}
 \end{equation}
 for $x\in C\cap\cD(E)$, $f\in F(x)$ and $x\in D\cap\cD(E)$, $g\in G(x)$, respectively. The functions $q_ke^{-L}$ increase to $Qe^{-L}\ge e^{-2V-L}$. So, by compactness, $v<c_0/2$ on $N$ and $v<c_1$ on $K$ if $k$ is large. On the other hand $v\ge1-e^{-L}\ge2c_0$ on $\cD(E)\setminus\cU$, and $v=1$ outside $\cD(E)$. Hence
 $\{v\le c_0\}\subset\cU$, and $c_0\le v(x)\le c_1$ implies $x\notin N$. For such $x$, \eqref{eq:v} with $s(x)=0$ gives the strict Zubov inequalities for $v$; in particular $\inner{\nabla v(x)}f<0$ and $v(g)<v(x)$. Let $x\in D$ with $v(x)\le c_0$. If $x\notin N$, then $v(g)<v(x)\le c_0$. If $x\in N$, then $v(g)\le1-e^{-s(x)}(1-v(x))\le v(x)+s(x)<c_0$.

 Let $K'=\cl\{v<1\}$, which is compact, and let $O\supset K'$ be bounded and open. If $v(x)<1$ and $x\in D$, then $v(g)<1$ and $g\in O$. So $(v,c_0,c_1)$ is an enclosure certificate on $O$ with the required properties. By compactness there is an $\eta>0$ such that the strict inequalities above hold with a margin on the larger band $c_0-\eta\le v\le c_1+\eta$, and $v(g)\le\max\{c_0,v(x)\}-\eta$ for $x\in D$ with $v(x)\le c_1+\eta$. Therefore all properties hold for every function $b$ that is close to $v$ in $C^1(\cl O)$, and networks with one hidden layer are dense in this space \cite[Thm.~3]{Hornik}.
\end{proof}

A network of this kind also bounds the cost. If $V$ and $W$ belong to the costs $\alpha,\beta$ of the theorem, then, as in \eqref{eq:growth}, for all $x\in O$ with $b(x)<c_1$
\begin{equation}\label{eq:band}
 1-b(x)\le\kappa\,(1-W(x)),\quad \kappa=\Bigl(1-\min_{E'}b\Bigr)e^{\sup_{E'}V},
\end{equation}
where $E'=\{x\in O:b(x)\le c_0\}$, and $\kappa$ is close to one if $b\approx0$ on $E'$ and $\cU$ is small.

The set $\{b\le c_0\}$ has the same DOA as $E$ and is an enclosure of $E$. So whatever compact pAS set a system has, there is a certificate that proves convergence from $K$ to an arbitrarily tight enclosure of it, and to verify the certificate one does not need to know $E$. The proof can be found by a $\delta$-complete solver \cite{GAC}: if the data, the network and $O$ are described by computable functions, then the negations of (E1)--(E3) are formulas on a compact set, and because (E1)--(E3) hold with a margin, the solver refutes these negations if its precision $\delta$ is small enough. (For a network that violates (E1)--(E3), it answers ``$\delta$-sat'', which decides nothing.) Results of this kind are known for differential equations \cite{GaoRobust}; for neural Lyapunov functions on large parts of the DOA of differential equations see \cite{LiuUniversal}.

\subsection{Learning from simulated solutions}
A \emph{label} at $x$ is the number $z(x)=1-e^{-J(\phi)}$ for \emph{some} solution $\phi$ from $x$, found by simulation. If solutions are not unique, one cannot simulate all of them, but in any case, up to the error of the simulation, $z(x)\le W(x)$.

\begin{proposition}\label{prop:learn}
 Let $\mu$ be a finite Borel measure on $\RR^n$ and let $z:\RR^n\to[0,1]$ be measurable with $z\le W$. Every $w\in\cS$ satisfies
 \[
  \int(w-z)^2d\mu\ \ge\ \int(W-z)^2d\mu+\int(w-W)^2d\mu .
 \]
 The infimum of the left-hand side over $w\in\cS$ is $\int(W-z)^2d\mu$, and minimising sequences converge to $W$ in $L^2(\mu)$. If $E$ is an enclosure, $\cS$ can be replaced by $\cS^\infty$.
\end{proposition}
\begin{proof}
 By Theorem~\ref{thm:main}(ii), $w\ge W\ge z$, and $(w-z)^2-(W-z)^2=(w-W)^2+2(w-W)(W-z)\ge(w-W)^2$. The proof of Theorem~\ref{thm:main}(iii) gives, for fixed $\delta$ and $\eps$, functions in $\cS$ that are bounded from above by functions $1-(1-\eps)q_k$, which decrease pointwise to a limit $\le1-(1-\eps)e^{-(1+\delta)V}$. By dominated convergence there are $w^i\in\cS$ with $\int(w^i-W)d\mu\to0$. The rest is clear.
\end{proof}

So the data need not be correct: labels that are too low do no harm, because the inequalities keep the function above $W$. Data without the inequalities give no guarantee, and the inequalities without data do not determine $W$; the constant $1$ satisfies them, too. For a network with fixed inner weights the inequalities \eqref{eq:supF} and \eqref{eq:supJ} are linear in the output weights $\gamma$, also for set-valued data. The fit is then a convex problem. The final proof does not depend on how the network was found: by Proposition~\ref{prop:encl} it suffices to verify (E1)--(E3).

\section{Example}\label{sec:example}
A pendulum with angle $x_1$ and angular velocity $x_2$ swings above a wall at $x_1=0.2$. When it hits the wall, a fraction of its speed is lost and it gets a kick whose strength is only known to be between $0.4$ and $0.5$:
\begin{equation}\label{eq:pend}
\begin{aligned}
 F(x)&=\{(x_2,\,-\sin x_1-0.1x_2)\},&&\!C=\{x_1\ge0.2\},\\
 G(x)&=\{0.2\}\times(-0.6x_2+[0.4,0.5]),&&\!D=\{x_1=0.2,\\[-2pt]
 &&&\hspace{3.1em}x_2\le0\}.
\end{aligned}
\end{equation}
From weak impacts the pendulum gains energy, from strong ones it loses energy, and it settles to irregular bounces. If it has too much energy, it goes over the top at $x_1=\pi$ and does not return. We want to know from which states this cannot happen, for all sequences of kicks. The attractor consists of all motions that remain possible after a long time. We do not know a formula for it, and there is none for the DOA.

\emph{Learning.} We simulated solutions with random kicks and used the points that they visited after a long time to define costs that vanish near these points. The costs of $12$ solutions from each of $6600$ initial points gave the labels of Section~\ref{sec:comp}. To these data we fitted
\begin{equation}\label{eq:net}
 b(x)=\gamma_0+\sum_{i=1}^{15}\gamma_i\tanh(a_{i1}x_1+a_{i2}x_2+d_i)
\end{equation}
with penalties for violations of (E1)--(E3) with a small margin, rounded the weights to three decimals (Table~\ref{tab:net}), and chose $c_0$ and $c_1$ on a grid. Nothing in this step is guaranteed, and nothing of it is used below.

\emph{Proof.} Let $\Sigma=C$, $O=(0,3.6)\times(-3,3)$, $c_0=0.16$, $c_1=0.95$. We verified (E1)--(E3) with dReal \cite{dReal} (version 4.21.06.2, precision $10^{-4}$). For (E2), for example, the solver shows that the constraints
\begin{gather*}
 0.2\le x_1\le3.6,\quad -3\le x_2\le3,\quad c_0\le b(x)\le c_1,\\
 \inner{\nabla b(x)}{(x_2,-\sin x_1-0.1x_2)}\ge0
\end{gather*}
have no solution. For (E3) the strength of the kick is one more variable in $[0.4,0.5]$. The answer ``unsat'' of dReal is a proof for the exact formula, up to errors in the solver; the answer ``$\delta$-sat'' would prove nothing. All answers were ``unsat''. The $37$ calls took about one second on eight processor cores. As controls we checked that the solver does not confirm false versions of the claims, and that the formulas agree with an independent evaluation of the network.

\emph{Result.} By Proposition~\ref{prop:encl}, every solution of \eqref{eq:pend} from $E^+=\{x\in C\cap O:b(x)<0.95\}$ enters $E=\{x\in C\cap O:b(x)\le0.16\}$ in bounded time and stays there, whatever the kicks are. $E$ is not empty, since $b(0.5,0.1)<0.01$. Maximal solutions from $E^+$ are complete, because they are bounded, one can flow from every point of $C\setminus D$, and $G(D)\subset C$. So there is an attractor $\As\subset E$, and $E^+$ is a part of its DOA. Fig.~\ref{fig:pend} shows the sets. For comparison we computed the DOA from the stable manifold of the saddle $(\pi,0)$ and the largest admissible speed at the wall;
$E^+$ covers $89\,\%$ of its part in the box $[0.2,3.6]\times[-3,3]$. This number is numerical and not proved.

By compactness, $b$ decreases with a margin on the band $c_0\le b\le c_1$. So if $\alpha,\beta$ are any costs for $E$ that satisfy Assumption~\ref{ass:cost}, $b$ satisfies the strict Zubov inequalities of Theorem~\ref{thm:nn} for the costs $\mu\alpha$, $\mu\beta$ with a small $\mu>0$; the factor $\mu$ changes $W$, but not its set $\{W<1\}$.

\begin{table}[t]
\caption{Weights of the network $b$ in \eqref{eq:net}, $\gamma_0=0.88$. These are the exact numbers of the proof.}\label{tab:net}
\centering\scriptsize\setlength{\tabcolsep}{2.2pt}\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}rrrrr@{\hskip 8pt}rrrrr@{}}
\hline
$i$&$\gamma_i$&$a_{i1}$&$a_{i2}$&$d_i$&$i$&$\gamma_i$&$a_{i1}$&$a_{i2}$&$d_i$\\[1pt]\hline\rule{0pt}{7pt}1 & $0.158$ & $0.861$ & $-1.753$ & $-2.642$ & 9 & $0.100$ & $-1.437$ & $-0.888$ & $5.013$\\
2 & $0.103$ & $-1.978$ & $0.918$ & $-1.915$ & 10 & $-0.017$ & $-2.334$ & $-0.638$ & $3.407$\\
3 & $0.295$ & $1.018$ & $1.178$ & $-2.610$ & 11 & $-0.141$ & $1.316$ & $0.396$ & $1.450$\\
4 & $-0.118$ & $0.434$ & $-1.919$ & $3.218$ & 12 & $-0.254$ & $-0.477$ & $0.963$ & $2.812$\\
5 & $0.126$ & $1.240$ & $-0.542$ & $-2.305$ & 13 & $-0.134$ & $1.534$ & $-1.242$ & $-4.690$\\
6 & $-0.215$ & $0.501$ & $1.064$ & $1.830$ & 14 & $0.195$ & $-0.825$ & $-1.790$ & $5.050$\\
7 & $0.291$ & $0.382$ & $1.505$ & $-2.652$ & 15 & $-0.132$ & $-1.498$ & $-0.004$ & $2.058$\\
8 & $0.492$ & $-0.633$ & $0.691$ & $5.424$ &  &  &  &  & \\
\hline
\end{tabular}
\end{table}
\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figs/pendulum.pdf}
\caption{Kicked pendulum \eqref{eq:pend}. All points between the thick line $b=c_1$ and the wall are proved to belong to the DOA. Shaded in blue: the enclosure $E$. Dots: points of simulated solutions after a long time. Grey: DOA, computed numerically. Black: the jump set $D$.}\label{fig:pend}
\end{figure}

\section{Conclusion}
The Zubov equation characterises the domain of attraction for all hybrid systems that satisfy the hybrid basic conditions. The solution $W$ is in general not continuous, but it is the largest subsolution and the infimum of supersolutions that are locally Lipschitz outside the target. Every compact part of the DOA is certified by smooth functions, in particular by neural networks. The attractor need not be known: a set that is verified by strict inequalities can take its place. The lifting argument, which turns a converse Lyapunov theorem into a statement
about a prescribed cost, does not depend on Zubov's transformation; we expect that it is useful for other worst-case costs of hybrid inclusions. Computational aspects for a larger class of examples will be treated in a separate paper.

\section*{Statement on the Use of AI}
The named author, Ivan O. Shevchenko, set the direction of this work and asked that any stable invariant set, including an equilibrium, can serve as the target $E$. Everything else was done by Claude, a large language model made by Anthropic (mainly the model Claude Opus~5.6; earlier work on the same problem also used Claude Fable~5.2): the definitions, the theorems and their proofs, the literature search, the programs, the example with its simulations and its verification with dReal, the figures, and the text of all sections.
The named author is actively preparing the paper for submission to a journal and will rewrite it substantially before that.


\end{document}